\documentclass[acmsmall,nonacm]{acmart}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{tikz}
\usepackage{flafter}
\ifdefined\mathbb\else
  \usepackage{amsfonts}
\fi

\setcitestyle{authoryear}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{observation}{Observation}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}{Example}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\EFone}{\ensuremath{\mathrm{EF1}}}
\newcommand{\EFX}{\ensuremath{\mathrm{EFX}}}
\newcommand{\EFonecg}{\ensuremath{\mathrm{EF1}^{c}_{g}}}

\newcommand{\majlt}{<_{\mathrm{maj}}}

\title[EF1 under Arbitrary Valuations]
{Envy-Freeness up to One Item under Arbitrary Valuations}

\author{Haris Aziz}
\affiliation{%
  \institution{UNSW Sydney}
  \city{Sydney}
  \country{Australia}}
\email{haris.aziz@unsw.edu.au}

\author{Simon Mackenzie}
\affiliation{%
  \institution{UNSW Sydney}
  \city{Sydney}
  \country{Australia}}
\email{simon.w.mackenzie@unsw.edu.au}

\author{Mashbat Suzuki}
\affiliation{%
  \institution{UNSW Sydney}
  \city{Sydney}
  \country{Australia}}
\email{mashbat.suzuki@unsw.edu.au}

\authorsaddresses{}

\begin{document}

\begin{abstract}
An allocation is envy-free up to one item (EF1) if, whenever one agent
envies another, ignoring a single item in either agent's bundle eliminates
that envy. Does every instance admit a complete EF1 allocation when an
item's marginal value can change sign? For three agents with arbitrary set
valuations, we prove existence and give an algorithm using $O(m^4)$ value
queries for $m$ items. For every $n\ge 8$, we
construct an instance with $n$ agents and $n+2$ items that has no complete
\EFone{} allocation. 
\end{abstract}

\maketitle

\section{Introduction}

We study the fair allocation of indivisible items whose marginal values can
change sign: the same item may benefit an agent when added to one bundle and
harm her when added to another. The allocation must be complete, so every item
is assigned and none may be discarded. An allocation is \emph{envy-free up to
one item} (\EFone{}) if, whenever an agent prefers another agent's bundle to
her own, ignoring some single item from one of the two bundles eliminates her
envy \citep{LMMS04a,Budi11a,CKM+16a,ACIW22a}. The ignored item may differ from one
comparison to the next.

For goods, chores and their mixtures, \EFone{} is guaranteed when, for each
agent, each item always weakly increases the value of a bundle or always
weakly decreases it \citep{BSV21a}; see also \citet{LMMS04a} for goods and
\citet{ACIW22a} for additive valuations. Two agents also admit
a complete \EFone{} allocation under arbitrary set valuations \citep{BBB+24a}.
Before this work, existence was open for arbitrary valuations
\citep{ACIW22a,BBB+24a,BKPR24a,ShVe26a}, even for three agents with identical
valuations \citep{BBB+24a,BKPR24a,LLSW24a}. This raises the following question.
\begin{center}
\emph{For which numbers of agents does every instance with arbitrary set
valuations admit a complete \EFone{} allocation?}
\end{center}
For three agents, such an allocation always exists (Theorem~\ref{thm:three}).
It can be found by asking the agents for the values of $O(m^4)$ bundles, where
$m$ is the number of items. Fix any ordering of the items. The allocation can
be chosen so that the recipient changes at most eight times along the order,
and so that every comparison that needs an ignored item can use one of the
same four items. For two agents, \citet{BBB+24a} show that at most one change
of recipient is needed: for any ordering of the items, some split into a prefix
and a suffix is \EFone{}, and the only comparison that may need a deletion can
ignore an item next to the split. Our proof is by contradiction. If no allocation of this form
worked, a counting argument modulo three would force the agents'
majority ranking of the three bundles to turn a full circle in two consecutive
stages, each of which adds two items. A local analysis of the agents' rankings
shows that this cannot happen.

For every $n\ge8$, there is an instance with $n$ agents and $n+2$ items that
admits no complete \EFone{} allocation (Theorem~\ref{thm:counterexample}).
In the eight-agent example, the agents have only four different valuations,
and each valuation takes seven values. The reason it fails can already be seen
when one agent receives three items, including a special item $q$, and
everyone else receives one. The agents form four groups of two, and each group
has its own distinguished item. Choose two groups whose distinguished items
lie outside the triple. Each of their four agents envies the triple, even
after ignoring one item, unless she receives the triple or her group's
distinguished item. These are only three bundles for four agents. The proof
also covers every other way of distributing the items. Existence remains open for four through seven agents
(Table~\ref{tab:results}).

\begin{table}[htbp]
\centering
\caption{Existence of complete \EFone{} allocations under arbitrary
valuations, where $n$ is the number of agents.}
\label{tab:results}
\begin{tabular}{lll}
\toprule
Agents & \EFone{} guaranteed? & Reference\\
\midrule
$n=2$ & yes & \citet{BBB+24a}\\
$n=3$ & yes & Theorem~\ref{thm:three}\\
$4\le n\le 7$ & open & \\
$n\ge 8$ & no & Theorem~\ref{thm:counterexample}\\
\bottomrule
\end{tabular}
\end{table}

Allowing only one ignored item per comparison matters even for three agents.
\citet{Dupr26a} proves that three agents with arbitrary valuations always
admit a balanced allocation when a comparison may ignore one item from each
bundle, a relaxation known as envy-freeness up to one good and one chore
(\EFonecg{}) \citep{SHS23a,BLV26a}. Here \emph{balanced} means that bundle
sizes differ by at most one. Dupr\'e la Tour also gives a three-agent instance
with nine items and identical valuations in which every balanced allocation
fails \EFone{}.
Theorem~\ref{thm:three} shows that one ignored item per comparison suffices for
three agents when bundle sizes may differ. Its proof, in
Sections~\ref{sec:model} and~\ref{sec:three}, uses a one-deletion version of the
matching framework that \citet{Dupr26a} develops for \EFonecg{}.

\section{Related Work}
\label{sec:related}

For goods (monotone nondecreasing valuations), \EFone{} allocations always
exist and can be computed in polynomial time via the envy-cycle elimination
algorithm of \citet{LMMS04a}. For chores (monotone nonincreasing valuations),
\citet{BSV21a} show that \EFone{} allocations can be computed efficiently by
eliminating \emph{top-trading} envy cycles. For additive valuations in which
each item may have a positive or a negative value, \citet{ACIW22a} define
\EFone{} for mixed goods and chores and give a polynomial-time double
round-robin algorithm. Beyond additivity, \citet{BSV21a} establish existence
for \emph{doubly monotone} valuations, in which each item is, for each agent,
either a good or a chore regardless of the rest of the bundle, a class defined
in an earlier arXiv version of \citet{ACIW22a}. For background
on fair allocation, see \citet{BCM16a,Roth15a,AAB+23a}; for mixtures of goods
and chores, see \citet{LLSW24a}.

For valuations that are not doubly monotone, the picture is fragmented.
In the conference version of their work, \citet{ACIW19a} claimed that a
generalized envy-graph algorithm, which extends the envy-cycle elimination
algorithm of \citet{LMMS04a}, gives \EFone{} allocations for arbitrary set
valuations. \citet{BBB+24a}, in the 2020 arXiv version of their paper, gave
a two-agent instance with identical valuations on which this algorithm fails,
and concluded that existence was open even for identical valuations.
\citet{BSV21a} showed that its adaptation to chores, which gives each chore to
an agent who envies no one and resolves arbitrary envy cycles, can fail
already for additive chores. Like \citet{BBB+24a}, the journal version
\citep{ACIW22a} lists the existence of \EFone{} allocations under arbitrary
non-monotone valuations as an open question.
Theorem~\ref{thm:counterexample} shows that, for every $n\ge8$, complete
\EFone{} allocations need not exist at all, so no algorithm can give the
guarantee claimed in the conference version.
\citet{BBB+24a} give a polynomial-time algorithm for two agents with
completely arbitrary valuations, use the \EFone{} definition of
\citet{ACIW22a}, propose four extensions to non-monotone valuations of
envy-freeness up to any item (\EFX{}), a notion introduced for goods by
\citet{CKM+16a}, and show that allocations satisfying some of these \EFX{}
variants, and hence \EFone{} allocations, always exist for Boolean
($\{0,1\}$-valued) valuations and for identical negative Boolean
($\{0,-1\}$-valued) valuations (their Theorems~7 and~9). They ask whether
\EFone{} exists for identical non-monotone valuations (their Question~12).
\citet{LLSW24a} ask whether \EFone{} allocations always exist for three or more
agents with arbitrary valuations, and note that this remains open even for
identical valuations (their Open Question~1).
\citet{BKPR24a} prove existence for negative Boolean valuations that need not
be identical (their Theorem~3), for identical trilean valuations, which take at
most three values, for any number of agents, and for separable single-peaked
valuations with three agents, or with any number of agents when all agents
have the same peak for each item type. They identify the case of three
identical agents with arbitrary valuations as an open problem. They also show
that if some items may remain unallocated, then for arbitrary valuations there
is always a partial \EFX{} allocation in which no agent envies any subset of
the unallocated items. \citet{ShVe26a} study Boolean valuations without
normalization, in which agents may value the empty bundle at different levels.
Combining results of \citet{BBB+24a} and \citet{BKPR24a}, they observe that
complete \EFone{} allocations still exist (their Theorem~1). \citet{CVZ23a} study order-neutral submodular
valuations whose marginal values lie in $\{-1,0,c\}$ for a positive integer
$c$, so an item can be a good when added to one bundle and a chore when added
to another. They compute leximin allocations efficiently; these allocations
are \EFone{} when the valuations are additive but need not be \EFone{} in
general. \citet{HPZ26a} study graph cut valuations shared by all agents, for which
giving every item to a single agent is already envy-free, and show that
\EFone{} allocations that are also socially optimal exist when the graph is a
forest. \citet{BaVe26a} show that allocations that are envy-free up
to three edits, that is, item additions or removals across the two compared
bundles, exist when valuations are subadditive on disjoint bundles and give
the grand bundle nonnegative value, and when valuations are nonnegative; for
nonnegative valuations they also obtain equitability up to three edits. A key
technical obstacle in this line of work is that the standard approach of
maintaining \EFone{} for partial allocations fails. \citet{BKPR24a} point out
that an item that remains to be assigned may be a chore for an envious agent
when added to her own bundle and a good for her when added to the bundle she
envies. For graph cut valuations, \citet[Proposition~4 of the full
version]{HPZ26a} give a partial allocation that is \EFone{}, in the sense where
only an item of the envied bundle may be ignored, but cannot be completed
while keeping this property. Our three-agent proof avoids partial allocations as an
invariant and argues about all placements of four items at once.

The relaxation \EFonecg{}, in which a comparison may ignore one item from
each of the two bundles, appears under the name envy-freeness up to one good
and one chore, written $\mathrm{EF}[1,1]$, in the work of \citet{SHS23a} on
additive valuations with capacity constraints. The first arXiv version of their
paper states it without further restriction; in the published version the two
ignored items must belong to the same category (their Definition~3.2), and
their Remark~3.5 discusses the unrestricted variant. \citet{BLV26a} study it for
non-monotone valuations and show that it can be achieved with connected
bundles on a path when all valuations are nonnegative or all are nonpositive.
For goods with monotone valuations on a path, discretized cake-cutting
arguments give connected \EFone{} allocations for at most four agents and
connected allocations that are envy-free up to two goods for any number of
agents \citep{BCF+22a}, and connected \EFone{} allocations for any number of
agents \citep{Igar23a}.
\citet{DuIg26a} also consider indivisible items arranged on a path. When the
number of agents is a prime power, arbitrary valuations admit a connected
\EFonecg{} allocation \citep[Corollary~1]{DuIg26a}, which they obtain by
transferring the cake-cutting theorem of \citet{AvKa21a} to paths; the first
case of that corollary recovers the result of \citet{BLV26a}. \EFonecg{} is also the relaxation
used in the balanced three-agent result of \citet{Dupr26a}. The distinction
from \EFone{} is visible on a single instance of our construction. Since
$8=2^3$, the eight-agent example admits the connected \EFonecg{} allocation of
\citet{DuIg26a} for any fixed item order, although every complete allocation
fails the one-deletion test.

Non-existence results so far concern stronger notions or additional
constraints. \EFX{} allocations may fail to exist for non-monotone valuations
even when \EFone{} allocations are guaranteed, for example for two agents with
identical valuations \citep{BBB+24a,BKPR24a} and for lexicographic preferences
over goods and chores \citep{HSVX23a}. For chores, they need not exist for
three agents with superadditive costs \citep{ChSa24a} or for four or more agents
with additive costs \citep{HeTa26a}. For goods, \citet{AMM+26a} recently
showed that they need not exist even for three agents with monotone submodular
valuations. For Boolean
valuations without normalization, \citet{ShVe26a} show that variants of
\EFone{} that allow a deletion from only one of the two bundles can fail to
exist, and that \EFone{} can be incompatible with Pareto optimality.
\EFone{} itself can fail when further requirements are imposed, such as
capacity constraints \citep{SHS23a}, conflict constraints \citep{HuHe22a},
connected bundles on a star \citep{BCF+22a}, balanced bundle
sizes \citep[Theorem~2]{Dupr26a}, maximality under conflict constraints
\citep{IMY25a}, transfer stability for graph cut valuations
\citep[Theorem~1 of the full version]{HPZ26a}, or Pareto optimality, for goods with subadditive or
superadditive valuations \citep[Theorem~3.3]{CKM+16a} and even with monotone
submodular valuations \citep{ChNi26a,MaSu26a}. We are not aware of an earlier instance
without a complete \EFone{} allocation, in the sense used here where a single
item from one of the two bundles may be ignored, when no further constraint is
imposed.

For divisible resources, a related question concerns contiguous pieces of a
cake when an agent may prefer an empty piece. \citet{Sega18a} proved that an
envy-free division then exists for three agents, and \citet{MeZe19a} proved
this for four agents and for any prime number of agents. For agents whose
closed preferences may depend on the entire division, and not only on the
piece received, \citet{AvKa21a} show that an envy-free division is guaranteed
precisely for prime-power numbers of agents. When all agents share one
continuous valuation of intervals that vanishes on empty pieces, an envy-free
division exists for every number of agents \citep{AvKa23a}. These topological
proofs exploit how preferences transform when the pieces of a division are
re-indexed; for three agents, \citet[Lemma~4.12]{Sega18a} derives existence
from a boundary-degree count modulo three. For indivisible items,
\citet{Dupr26a} uses such a symmetry, the cyclic relabelling of three labelled
bundles, together with acceptable labels, a Hall-type obstruction and Dold's
theorem \citep{Dold83a}, to obtain the balanced three-agent result discussed in
the introduction. Our three-agent proof uses a one-deletion version of this
framework, including the cyclic relabelling, and replaces the topological step
by a count modulo three. The count is a
combinatorial Stokes-type identity of the kind developed by \citet{HSSZ09a},
who use the minimal free resolution for a finite cyclic group to obtain
combinatorial Stokes formulas and, from them, Dold's theorem.

\section{Model and Definitions}
\label{sec:model}

Let $N=\{1,\ldots,n\}$ be a set of $n\ge2$ agents and let $M$ be a finite set
of $m$ indivisible items. Agent $i$ has a valuation $v_i:2^M\to\R$. Since
adding a constant to a valuation changes none of the comparisons below, we
normalize $v_i(\emptyset)=0$. We write $S+g=S\cup\{g\}$ for
$g\notin S$ and $S-g=S\setminus\{g\}$ for $g\in S$. Following
\citet{BKPR24a}, removing one item from a bundle $S$ gives a \textbf{child} of
$S$.

An \textbf{allocation} $A=(A_1,\ldots,A_n)$ is an ordered partition of $M$,
where $A_i$ is the bundle of agent $i$. Bundles may be empty. All allocations
in this paper are complete: every item is allocated.

\begin{definition}[\EFone{}; \citealp{ACIW22a}]
An allocation $A$ is \textbf{envy-free up to one item} (\EFone{}) if, for
every $i\ne j$, either $v_i(A_i)\ge v_i(A_j)$ or there is an item
$g\in A_i\cup A_j$ such that
\[
 v_i(A_i\setminus\{g\})\ge v_i(A_j\setminus\{g\}).
\]
\end{definition}

Ignoring an item does not move it. For the comparison with $j$, agent $i$ may
ignore one item of either bundle. Since the two bundles are disjoint,
only one side of the displayed inequality changes. A different comparison may
use a different item. For monotone nondecreasing valuations, deleting from
the envied bundle gives the usual definition for goods \citep{Budi11a,CKM+16a}.
For monotone nonincreasing valuations, deleting from the envious agent's bundle
gives the usual definition for chores \citep{ACIW22a,BSV21a}.

When agent $i$ holds $X$ and compares it with $Y$, we say that she
\textbf{passes} against $Y$ if the condition of the definition holds, and that
she \textbf{fails} otherwise. The best and the worst value she can reach by
removing at most one item from a bundle $X$ are the upper and lower
one-deletion envelopes of \citet{Dupr26a},
\begin{align*}
 H_i(X)&=\max\bigl(\{v_i(X)\}\cup\{v_i(X-g):g\in X\}\bigr),\\
 L_i(X)&=\min\bigl(\{v_i(X)\}\cup\{v_i(X-g):g\in X\}\bigr).
\end{align*}

\begin{observation}
\label{obs:fail}
Agent $i$ holding $X$ fails against $Y$ if and only if
$H_i(X)<v_i(Y)$ and $v_i(X)<L_i(Y)$.
\end{observation}

The first inequality tests the best deletion from the agent's own bundle
against the intact target. The second tests her intact bundle against the
least valuable version of the target. Comparing $H_i(X)$ with $L_i(Y)$
instead would allow one deletion on each side, which gives the relaxation
\EFonecg{} \citep{SHS23a,BLV26a} discussed in Section~\ref{sec:related}.

\begin{example}
\label{ex:one-deletion}
Consider a comparison from the instance in Section~\ref{sec:eight}, in which
each agent has a distinguished item. Agent $i$ holds a singleton $\{x\}$ other
than her distinguished item, worth $-4$, and compares it with a triple
$T=\{q,a,b\}$ worth $1$. Each pair containing $q$ is worth $-1$. If her
distinguished item lies outside $T$, then $\{a,b\}$ is worth $-3$.
Deleting $x$ gives $0<1$, and the least valuable deletion from $T$ leaves
$-3>-4$. Thus $H_i(\{x\})=0<v_i(T)$ and $v_i(\{x\})=-4<L_i(T)=-3$.
Deleting both $x$ and $q$ would eliminate the envy, at the cost of two
deletions in one comparison. Now consider an agent whose distinguished item
is $a$, holding the same singleton. For her $\{a,b\}$ is worth $-5$.
She passes against $T$ by deleting $q$, since $-4\ge-5$.
\end{example}

It is often convenient to separate a partition of the items from the
assignment of its bundles to agents. A partition of $M$ into $n$ labelled
bundles, some possibly empty, is a partition into \textbf{slots}. Agent $i$
\textbf{accepts} a slot if she passes against every other slot when she holds
it. A \textbf{favourite} slot of agent $i$ maximizes $v_i$ among the slots.
Every agent accepts each of her favourite slots, since she passes without
removing anything.

\begin{observation}
\label{obs:matching}
A partition into slots can be assigned to the agents as an \EFone{} allocation
if and only if the bipartite graph joining each agent to the slots she accepts
has a perfect matching.
\end{observation}

This is the one-deletion analogue of the matching formulation of
\citet[Section~3]{Dupr26a}. There a label is acceptable to an agent if the
corresponding bundle passes the \EFonecg{} test against every bundle, and
assigning distinct acceptable labels yields an \EFonecg{} allocation.
To exclude every \EFone{} allocation, it suffices to find a matching
obstruction in every partition, including those with empty slots.
For three agents, Hall's theorem \citep{Hall35a} gives a particularly simple
obstruction. \citet[Lemma~1]{Dupr26a} turns Hall obstructions for any number
of agents into an equivariant map, which is the starting point of the
topological argument mentioned in Section~\ref{sec:related}.
Every agent accepts a favourite, so the matching test fails precisely when
some slot is accepted by nobody or two agents each accept only the same slot.
We also use this criterion for the placements in Section~\ref{sec:three},
where only specified items may be deleted.

\section{Three Agents}
\label{sec:three}

For a fixed item order, a \emph{run} is a maximal interval of consecutive
items assigned to the same agent. We use slots $0,1,2$ and do arithmetic on their
labels modulo three.

\begin{theorem}
\label{thm:three}
Fix any ordering of $m$ items. For three agents with arbitrary valuations,
there is a complete \EFone{} allocation with at most nine runs in total and a
set $D$ of at most four items such that every comparison requiring a deletion
has a witness in $D$. The allocation and $D$ can be found with $O(m^4)$ value
queries.
\end{theorem}

\subsection{The search}

Assume $m\ge5$. Mark four positions $k_1<k_2<k_3<k_4$ and choose
$a,b\in\{1,2\}$. These choices form a \emph{pattern}. The marked items form
$D$. The marks divide the remaining items into five intervals. In order
from left to right, their slots are
\begin{equation}
\label{eq:family}
 2+a+b,\qquad 1+a+b,\qquad 1+b,\qquad b,\qquad 0 \pmod 3.
\end{equation}
Intervals may be empty. For instance, marking positions $2,4,6,8$ of nine
items and taking $a=b=1$ gives
\[
   1,\quad \star,\quad 0,\quad \star,\quad 2,\quad
   \star,\quad 1,\quad \star,\quad 0 .
\]
A \emph{placement} puts each mark in a slot or leaves it unassigned,
keeping the unmarked items in their prescribed slots. A \emph{completion}
puts all four marks in slots. For every pattern, try every completion and
every bijection of slots to agents. Return the first \EFone{} allocation
that uses only marked items as deletion witnesses, together with $D$. The five intervals and four marks give at most nine runs.

If $B_s$ is the set of unmarked items in slot $s$, every bundle tested,
including after a deletion, is $B_s\cup U$ for some $U\subseteq D$. Thus
$3\cdot3\cdot 2^4=144$ queries per pattern suffice for all $3^4$ completions
and all $3!$ assignments. The total is at most $576\binom m4$ queries.

\paragraph{Proof idea}
Suppose the search fails. Inserting two marks in either order gives a
square. We shall use the majority ranking of the slots to trace a walk
around a hexagon. A count modulo three forces two successive squares
whose walks both wind around the hexagon (Figure~\ref{fig:squares}).
We read the squares in reverse order. Winding on the second forces
two agents to agree on the order of five bundles in and around the common
corner $Q$.
We then show that their agreement restricts the rankings on the first
square enough to prevent a full turn there.
The overall strategy parallels the three-agent argument of
\citet[Theorem~5]{Dupr26a} for \EFonecg{}, which combines acceptable labels,
Hall obstructions and the cyclic relabelling of the three bundles with Dold's
theorem. Here acceptance uses the one-deletion test, and a count modulo three
replaces the topological step.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.0,
  v/.style={circle,fill,inner sep=1.6pt},
  e/.style={->,>=stealth,thick},
  every node/.style={font=\small}]
\node[v,label={[align=center]left:four marked\\items unassigned}] (S) at (0,0) {};
\node[v] (A) at (2.1,1.25) {};
\node[v] (B) at (2.1,-1.25) {};
\node[v] (Q) at (4.2,0) {};
\node[align=center,inner sep=1pt] (Qlabel) at (4.2,1.32)
  {$Q$\\[-2pt]\scriptsize two items unassigned};
\draw[thin,black!55] (Qlabel.south) -- (Q.north);
\node[v] (C) at (6.3,1.25) {};
\node[v] (D) at (6.3,-1.25) {};
\node[v,label={[align=center]right:all items\\assigned}] (P) at (8.4,0) {};
\draw[e] (S) -- node[above left]{$+u_1$} (A);
\draw[e] (S) -- node[below left]{$+u_2$} (B);
\draw[e] (A) -- node[above right]{$+u_2$} (Q);
\draw[e] (B) -- node[below right]{$+u_1$} (Q);
\draw[e] (Q) -- node[above left]{$+g$} (C);
\draw[e] (Q) -- node[below left]{$+h$} (D);
\draw[e] (C) -- node[above right]{$+h$} (P);
\draw[e] (D) -- node[below right]{$+g$} (P);
\node at (2.1,0) {first square};
\node at (6.45,0) {second square};
\end{tikzpicture}
\caption{Each square inserts two marked items in either order. To measure
winding, follow one route forward and the other backward. At $Q$ only $g$ and
$h$ remain unassigned. The count forces both squares to wind. If the search fails, the
rankings around $Q$ rule this out.}
\label{fig:squares}
\Description{Two diamonds share the corner Q. The first places u1 and u2 in
either order. At Q two items remain unassigned. The second diamond places
these items, g and h, in either order.}
\end{figure}

\subsection{Counting full turns}

For the count, allow all placements of the $m$ items with at most four
items unassigned, whether or not they come from a pattern.
An edge inserts one unassigned item in a specified slot. A square specifies
two such insertions and follows one order forward and the other backward.
Let $\rho$ add one to each slot label, leaving unassigned items in place;
this is the cyclic relabelling of the three bundles used by \citet{Dupr26a}.

Give each placement $P$ a label $\theta(P)$ modulo six, with
$\theta(\rho P)=\theta(P)+2$. On an edge $P\to P'$ choose an integer
\emph{step} congruent to $\theta(P')-\theta(P)$ modulo six. Keep the step
unchanged under $\rho$ and negate it when traversing the edge backwards.
The sum of steps around a square is divisible by six. Its quotient by six
is the \emph{winding} of the square.

\begin{lemma}[Counting lemma]
\label{lem:count}
For $m\ge5$ and any such labels and steps, some pattern has two successive squares
with nonzero winding. Starting with the four marks unassigned, the first
square inserts two of them and the second inserts the other two.
\end{lemma}

Appendix~\ref{app:count} proves the lemma by applying the same elementary
count twice. The count is a combinatorial Stokes-type identity for the cyclic
group of order three, in the spirit of \citet{HSSZ09a}. The rest of the proof
concerns only rankings and matchings.

\subsection{From rankings to steps}

Assume for the rest of the argument that the search fails for every
pattern. Refine each agent's ranking of distinct bundles to a strict
total order once and for all. When slots $s$ and $s+1$ are both empty,
rank $s$ below $s+1$. At least one item is always assigned. Within any pattern
a fixed unmarked item stays in its slot, so only the other two slots can
ever be empty. Thus each agent has a consistent strict order on the
slot contents compared below. A pass in this order is a pass for the
original values. The rule commutes with $\rho$.

At each placement compare the slots by majority. Write $A\majlt B$ if
at least two agents rank $A$ below $B$. For a transitive majority, write
$st$ for the order with $s$ lowest and $t$ highest. Label the six orders
$0,\ldots,5$ in the cyclic order
\[
 01,\quad 02,\quad 12,\quad 10,\quad 20,\quad 21 .
\]
Relabelling by $\rho$ advances two steps. Each pairwise comparison holds
at three consecutive labels (Figure~\ref{fig:hexagon}). An insertion
preserves the comparison of the two untouched slots. Hence between
transitive endpoints we take the unique \emph{short step} in
$\{-2,-1,0,1,2\}$. For example, the step from $21$ to $02$ is $+2$,
via $01$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.3, every node/.style={font=\small}]
\draw[line width=4pt, gray!35] (180:1.3) arc (180:60:1.3);
\draw[thick] (0,0) circle (1.3);
\draw[->,>=stealth,thick] (108:0.98) arc (108:72:0.98);
\foreach \lab/\ord [count=\k from 0] in
  {01/{0<2<1},02/{0<1<2},12/{1<0<2},10/{1<2<0},20/{2<1<0},21/{2<0<1}}
{
  \pgfmathsetmacro{\ang}{120-60*\k}
  \pgfmathsetmacro{\anc}{\ang+180}
  \fill (\ang:1.3) circle (1.9pt);
  \node[font=\footnotesize,inner sep=0pt] at (\ang:0.99) {$\k$};
  \node[anchor=\anc, align=center, inner sep=1pt] at (\ang:1.55) {$\lab$\\[-1pt] {\color{black!80}\footnotesize$\ord$}};
}
\end{tikzpicture}
\caption{The six majority orders. Inside the circle are the labels $0$ to $5$.
Outside, the first digit is the lowest slot and the second the highest. If slot $2$ receives
an item, the relative order of $0$ and $1$ stays fixed. When $0$ is below
$1$, both transitive endpoints therefore lie on the shaded arc.}
\label{fig:hexagon}
\Description{Clockwise from label zero, the six orders are 01, 02, 12, 10, 20,
21. An arrow points clockwise. The shaded arc runs from 21 through 01 to 02,
the three orders in which slot zero ranks below slot one.}
\end{figure}

\paragraph{What a failed matching implies}
Fix a pattern. All deletions in what follows are of marked items.
At any completion the following rule holds.
\begin{quote}
\emph{If two agents accept a slot, the other two slots cannot be accepted
by distinct agents.}
\end{quote}
Indeed, either some slot is unaccepted or two agents accept only the
same slot, by the matching criterion in Section~\ref{sec:model}.
In the former case the unaccepted slot is one of the other two. In the
latter case the slot accepted by two agents must be that common slot, so
only the third agent is left to accept either of the other two slots. In particular, if each of two slots is accepted by at least two
agents, nobody accepts the third.

An agent who accepts only one slot is \emph{locked} to it. Both other
slots then fail against it, since failure is transitive. Indeed, if $A$
fails against $B$ and $B$ against $C$, every tested version of $A$ ranks
below $B$, which ranks below every tested version of $C$.
We will often use one consequence of the matching rule. If one agent
accepts all three slots and at least two agents accept $B$, both
other agents are locked to $B$.

A \emph{parent} has just one mark unassigned. An agent's favourite at a
parent is accepted at every completion of that parent, since she can
ignore the last item wherever it goes. Thus at each parent and completion
two agents share a favourite, or distinct favourites would give a matching.
We call this shared favourite the \emph{majority favourite}. It beats
both other slots, so the majority order is transitive.

Moreover, a completion and all its parents lie on one three-label arc.
Indeed, two agents have the same slot $A$ failing against the same slot
$B$. This is immediate for two agents locked to $B$. If nobody accepts
$A$, two agents must reject it against the same opponent. The comparison
$A\majlt B$ survives the removal of any one mark, by the definition of
failure. Consequently, the path from one parent through a common
completion to another parent gives exactly the short step between them.

\paragraph{Parents with a common completion}
Suppose $Q$ has two unassigned marks $g,h$. Inserting $g$ in any of the
three slots gives a \emph{$g$-parent}, and similarly for $h$. Every
$g$-parent shares a completion with every $h$-parent. We will use two
facts about these pairs.
\begin{itemize}
\item If their majority favourites differ, nobody accepts the third
slot at the common completion. This follows from the matching rule,
since each majority favourite is accepted there by at least two agents.
\item If a $g$-parent has two distinct individual favourites, every
$h$-parent has its majority favourite among those two, and conversely
with $g,h$ interchanged. Otherwise the first fact excludes one of the
two individual favourites, yet both remain acceptable.
\end{itemize}
Also, when the marks enter different slots, an agent who favoured the
untouched slot at $Q$ still accepts it. In each comparison she can drop
the new item from the target.

\paragraph{Cyclic majorities}
In a majority cycle, each comparison has exactly two supporters and the
agents' orders are the three rotations of one another. Indeed, each agent
supports at most two of the three comparisons, and six votes are needed.
In particular, every slot is someone's favourite.

\begin{lemma}
\label{lem:cyclic}
If a placement $Q$ of a pattern has a cyclic majority and two unassigned
marks, we can choose its label and outgoing steps so that every square
starting there has winding zero.
\end{lemma}

\begin{proof}
Let $F_g$ be the set of majority favourites at the $g$-parents, and $F_h$
the set at the $h$-parents. Each set has size at least two. For any
proposed common favourite, choose a slot that beats it at $Q$ and insert
the mark in the remaining slot.
Also, a unanimous favourite at a parent must be the slot that received
the mark, since the two untouched slots have a split comparison.

If $F_g$ has size three, the second fact above makes every $h$-parent
unanimous. Thus $F_h$ also has size three and every $g$-parent is
unanimous. The argument is symmetric if $F_h$ has size three. If instead
the sets are distinct pairs, a favourite exclusive to either pair must
again be unanimous at its parent. Either way, a $g$-parent and an
$h$-parent favour two different slots that received the marks. The
untouched slot must then be rejected by everyone, yet it was someone's
favourite at $Q$.

Thus $F_g=F_h$ is a pair. The four labels with one of these favourites
are consecutive. Give $Q$ the first of the two middle labels in clockwise
order and use short steps to its parents. The endpoints of this
four-label arc are three steps apart, so they cannot be parents of the same
completion. Thus for each square the short step between its parents stays
within the arc. The two routes have the same total step.
\end{proof}

Apply this rule also to the cyclic relabellings of each such $Q$.
It is consistent even when patterns overlap, since it depends only on
the six parents and the chosen middle label rotates with them.
For any remaining cyclic placement, use the label of the first agent's
order.

One convention is needed at a cyclic start with four items unassigned.
For an insertion leading to a transitive order, count steps first to
the middle of the three-label arc fixed by
the untouched comparison, then within that arc to the endpoint. Always go
clockwise to the middle, using zero steps if already there.
All unspecified steps may be chosen freely subject to the congruence and
symmetry rules. This is possible by choosing once per orbit under $\rho$,
since some item is always assigned.

\subsection{What the second square forces}

Apply Lemma~\ref{lem:count}. By Lemma~\ref{lem:cyclic}, the common corner
$Q$ has a transitive majority. Call its slots $X,Z,Y$ in increasing
majority order, and their contents $x,z,y$. Let $g,h$ be the two marks
still unassigned. We write $x+g$ for $x\cup\{g\}$ and similarly for the
other bundles.

\begin{lemma}
\label{lem:chain}
After interchanging $g$ and $h$ if necessary, two agents each rank
\[
                  y+h < x < z < y < x+g .
\]
\end{lemma}

\begin{proof}
Replace the path through the completion by the short step between the
two parents. The resulting triangle winds. Each side takes at most two
steps, so all three take two steps in the same direction. Reading the
hexagon from $X<Z<Y$, the parents have majority orders
\[
                 Z<Y<X \qquad\text{and}\qquad Y<X<Z .
\]
Only an insertion into $X$ can reverse both comparisons involving $X$.
Likewise the second parent inserts into $Y$. Call the insertions
$g\to X$ and $h\to Y$. Their majority favourites are $X$ and $Z$,
so nobody accepts $Y$ at their common completion.

At least one agent ranks $x<z<y$ by intersection of the two majorities.
If only one does, both adjacent comparisons are split. At the $h\to Y$
parent the individual favourites then include both $X$ and $Z$, since
$Y$ is excluded and $X,Z$ keep their split comparison. Thus no $g$-parent
can have majority favourite $Y$. In particular, $g\to Z$ favours $Z$,
since $X\majlt Y$ is unchanged. The $g$-parents therefore favour both
$X$ and $Z$. At $h\to X$ a majority favourite $Y$ would have to be
unanimous, impossible since $Z,Y$ are split. Hence $h\to X$ favours $X$.
But pairing it with $g\to Z$ excludes the untouched $Y$, which the agent
with $x<z<y$ still accepts.

Choose two agents with $x<z<y$. Each can hold $y+h$ against $z$ by
dropping $h$, so each must fail against $x+g$. Dropping $g$ from the
target and $h$ from the held bundle in separate tests gives
$y+h<x$ and $y<x+g$, as required.
\end{proof}

\subsection{Why the first square cannot wind}

Call the two agents of Lemma~\ref{lem:chain} the \emph{chain agents}.
Moving backwards from $Q$, remove at most one mark of the first square
from each slot. Denote the resulting contents by $\bar x,\bar z,\bar y$,
keeping the old content when nothing is removed from a slot.

\begin{lemma}
\label{lem:stable}
The resulting majority is transitive and still ranks $X$ below $Y$.
In fact, at least two agents each rank both $x$ and $\bar x$ below
both $y$ and $\bar y$.
\end{lemma}

The proof in Appendix~\ref{app:local} groups four completions of $Q$ into two pairs.
Within each pair, acceptance of $X$ in one completion excludes it in
the other. This gives the stronger comparison and leaves only two
cases to check when removing a mark from $Z$.

\begin{proof}[Proof of Theorem~\ref{thm:three}]
If the first square inserts its marks into different slots,
Lemma~\ref{lem:stable} puts all four corners on the same three-label arc,
the one for $X\majlt Y$. Steps within that arc telescope to zero.

If the two marks enter the same slot, the other two slots keep their
comparison throughout. All corners except possibly the start are
transitive by Lemma~\ref{lem:stable}. If the start is transitive the same
arc argument applies. If it is cyclic, both routes first go to the same
middle label by our convention, then stay within the arc. Again the
winding is zero. Either case contradicts Lemma~\ref{lem:count}.

This proves that the search succeeds for $m\ge5$. For $m<5$, append
$5-m$ items ignored by everyone and then discard them. Any comparison
witnessed by an added item already passes without deletion. There are
at most four original items, so we can take all of them as $D$ and find
the allocation by querying all subsets.
\end{proof}

\section{Counterexamples for Eight or More Agents}
\label{sec:eight}

The guarantee for three agents does not extend to all numbers of agents.

\begin{theorem}
\label{thm:counterexample}
For every $n\ge8$ and $m\ge n+2$, there is an instance with $n$ agents and $m$
items that admits no complete \EFone{} allocation. There are four distinct
valuations, each taking seven values. When $m=n+2$, every agent also strictly
prefers the empty bundle to every singleton and every pair.
\end{theorem}

Consider first eight agents and ten items. Divide the agents into four groups
of two, and give each group its own distinguished item, $z_1$, $z_2$, $z_3$ or
$z_4$.
A fifth item $q$ plays a different role. Suppose one agent receives a triple
$T$ containing $q$ and the other seven agents receive singletons. For an agent
whose distinguished item lies outside $T$, the only acceptable singleton is
the one holding her distinguished item. Indeed, any other singleton fails against $T$ by the
calculation in Example~\ref{ex:one-deletion}. Since $T$ contains at most two
distinguished items, choose two groups whose distinguished items are outside
it. Their four agents can collectively accept only $T$ and the two singletons
holding their distinguished items. By Observation~\ref{obs:matching}, these three
slots cannot serve all four agents.

We now give the construction for $n\ge8$ and $m=n+2$. Let $M=R\cup\{q\}$
with $|R|=n+1$. Divide the agents into four groups of at least two, and
choose a different \textbf{distinguished item} in $R$ for each group.
For an agent in the group with distinguished item $z$,
Table~\ref{tab:counterexample} gives the value of every bundle $S$.
To read the table, first check whether $S$ contains $q$. For bundles without $q$, the distinction
between the last two columns matters only for singletons and pairs.

\begin{table}[htbp]
\caption{Value of $S$ for an agent with distinguished item $z$, when
$m=n+2$. The first value column also covers bundles containing both $q$ and
$z$. A dash denotes an impossible case.}
\label{tab:counterexample}
\centering
\begin{tabular}{lccc}
\toprule
$|S|$ & $q\in S$ & $q\notin S,\ z\in S$ & $q,z\notin S$\\
\midrule
$0$               & ---  & ---  & $0$\\
$1$               & $-1$ & $-2$ & $-4$\\
$2$               & $-1$ & $-5$ & $-3$\\
$3$               & $1$  & $-2$ & $-2$\\
$4,\ldots,n-1$    & $1$  & $-1$ & $-1$\\
$n$ or more       & $1$  & $1$  & $1$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:counterexample}]
Every singleton and every pair has a negative value, there are four
valuations, and they use seven values. We show that no partition into $n$
slots can be assigned as an \EFone{} allocation. Every failure below is
strict. We write $H$ and $L$ for the quantities of Observation~\ref{obs:fail}
in the valuation of the agent making the comparison.

\emph{Case 1. All slots are nonempty.} There are two items in excess of one
per slot, so the nonsingletons consist of either two pairs or one triple.
Consider the slot containing $q$.
\begin{itemize}
\item \emph{$q$ is alone.} Every nonsingleton $P$ lies in $R$ and has size two
or three. Its holder has $H(P)\le-2$. She fails against $\{q\}$, whose value
is $-1$ and whose only child has value $0$.
\item \emph{$q$ is in a pair $\{q,x\}$.} Let $P\subseteq R$ be the other
pair and let $z$ be its holder's distinguished item. If $z\in P$, then
$H(P)=-2<-1=v(\{q,x\})$ and $v(P)=-5<-4\le L(\{q,x\})$, so she fails.
If $z\notin P$, then $H(P)=v(P)=-3$. When $x=z$, she fails against $\{q,x\}$
because $L(\{q,x\})=-2$ and $v(\{q,x\})=-1$. When $x\ne z$, the singleton
$\{z\}$ is a slot with value $-2$ and child value $0$, so she fails against it.
\item \emph{$q$ is in a triple $T$.} Choose two groups whose distinguished
items are outside $T$. They have at least four agents between them. Fix an
agent from either group. Any singleton other than her distinguished item has
value $-4$ to her and $H=0$. The triple has value $1$ and $L(T)=-3$, so
holding such a singleton she fails against $T$. Thus the agents in the two selected groups have
at most three acceptable slots between them, as in the eight-agent example.
\end{itemize}

\emph{Case 2. Some slot is empty.} In a candidate \EFone{} assignment, the
holder of every nonsingleton $Y$ must pass against the empty slot, so
$H(Y)\ge0$. Neither $Y$ nor any of its children is empty. Thus $Y$ or one of
its children has value $1$. By Table~\ref{tab:counterexample}, $Y$ must
contain $q$ and at least two items of $R$, or be a subset of $R$ of size at
least $n$. Any two such bundles intersect. In particular, a subset of $R$ of
size at least $n$ omits at most one item of $R$. Hence there is just one
nonsingleton $Y$. There are at most $n-1$ nonempty slots, so $|Y|\ge4$.

If $Y=M$, an agent with an empty slot fails, since $Y$ and
all its children are worth $1$. If $Y=R$, the holder of $\{q\}$ fails, since
$v(\{q\})=-1$, $H(\{q\})=0$, and $R$ and all its children are worth $1$. If $Y$
is a subset of $R$ with $n$ items, the holder of the other item of $R$ has value
at most $-2$ and $H=0$, while $v(Y)=1$ and $L(Y)=-1$. If $q\in Y$ and
$5\le |Y|<|M|$, some singleton slot lies in $R$, and its holder
fails in the same way, since every child of $Y$ is worth at least $-1$. If
$q\in Y$ and $|Y|=4$, then $v(Y)=1$ and $L(Y)=-2$. The $n-2\ge6$
singleton slots go to different agents, at most four of whom receive their own
distinguished items. Any other singleton holder has value $-4$ and $H=0$, and
fails.

Thus no partition with $n+2$ items admits an \EFone{} assignment. For $m>n+2$,
add $m-n-2$ items that every agent ignores. Discarding them from an \EFone{}
allocation of the larger instance would give an \EFone{} allocation of the
original one, since a removal of an ignored item can be replaced by no removal.
The projection preserves all four valuation types and the seven levels of each.
\end{proof}

If strict preference for the empty bundle over every singleton and pair is
desired also when $m>n+2$, an eighth value suffices. Give every nonempty bundle
consisting solely of added items value $-1/2$. Give every other bundle the
value of its projection onto the original items. Every strict comparison
between projected bundles has an integer gap of at least one, so it stays
strict under this change. In particular, a failed comparison in the projected
allocation still fails after each permitted deletion in the larger instance.
A deletion of an added item tests the same projected bundles as no deletion.
This preserves nonexistence, and every singleton and pair now has negative
value.

In a separate variant, one can make all bundle values distinct for each
valuation type. Every failed comparison is strict and there are finitely many
allocations, so sufficiently small perturbations preserve nonexistence.

The construction needs two agents in every group: with seven agents in groups
of sizes $(2,2,2,1)$, the same valuations admit \EFone{} allocations.

\section{Conclusions}
\label{sec:conclusions}

For three agents, \EFone{} is guaranteed for arbitrary set valuations. For every
$n\ge8$, the four-group construction gives a counterexample. The cases
$n=4,5,6,7$ remain open. In particular, we do not know whether the cyclic
count and the local matching argument extend to five or seven agents. For cakes in which an agent may prefer an empty
piece, envy-free divisions exist for four agents and for every prime number of
agents \citep{MeZe19a}, and \citet[Appendix~A]{Dupr26a}
discusses obstacles to extending a cyclic-relabelling argument for indivisible
items to more than three agents. Any
such extension cannot follow the prime-power pattern of the divisible case
\citep{AvKa21a}, since the one-deletion guarantee already fails for $n=8=2^3$, where the
relaxation \EFonecg{}, which ignores one good and one chore, is still
guaranteed \citep[Corollary~1]{DuIg26a}.

Theorem~\ref{thm:three} covers identical valuations for three agents. Our
counterexample uses four valuation types, leaving open the question of
\citet[Question~12]{BBB+24a} whether \EFone{} allocations always exist when
all agents have identical valuations \citep[see also][Open
Question~1]{LLSW24a}. Special cases are settled. \EFone{} allocations exist
for every number of agents with identical trilean valuations \citep{BKPR24a}
and with an identical valuation that is subadditive on disjoint bundles and
gives the grand bundle nonnegative value \citep[Corollary~6.2]{HHSY26a}. Since
\EFone{} coincides with equitability up to one item when valuations are
identical, results of \citet{HHSY26a} also give \EFone{} allocations when the
common valuation is nonnegative on every bundle (their Theorem~5.1) and, in the
full version of their paper, when it is nonpositive on every bundle or
superadditive on disjoint bundles with nonpositive value for the grand bundle
(Corollaries~7.3 and~7.6 there). For identical
valuations,
\citet[Corollary~1]{DuIg26a}
show, using the equipartition theorem of \citet{AvKa23a}, that an allocation
that is envy-free up to one good and one chore always exists, for every number
of agents. A shorter combinatorial proof for three agents might also make it
easier to combine \EFone{} with efficiency, though not with Pareto optimality
in general: \EFone{} and Pareto optimality can be incompatible already for two
agents sharing a subadditive or a superadditive valuation over goods
\citep[Theorem~3.3]{CKM+16a}, for two agents with monotone submodular
valuations \citep{ChNi26a,MaSu26a}, and, for every number of agents, under an
identical valuation \citep[Proposition~6]{ShVe26a}. Finally, balanced \EFone{} can
fail even for three identical agents \citep{Dupr26a}. We do not know how
small the difference between the largest and smallest bundle sizes can always
be made in a three-agent \EFone{} allocation.

\section*{Declaration of generative AI and AI-assisted technologies}

The main results of this paper, the existence proof for three agents
(Theorem~\ref{thm:three}) and the counterexamples for eight or more agents
(Theorem~\ref{thm:counterexample}), were found by GPT-6.3~Astra (OpenAI) in
December 2026, when it was run on our research repository for this problem.
That repository already contained earlier work on the problem, including
partial results and search tools developed with earlier AI models. We also
used Claude Opus~5.5 (Anthropic) for writing assistance. 


\newpage

\bibliographystyle{ACM-Reference-Format}
\bibliography{references}

@article{AAB+23a,
  author  = {Georgios Amanatidis and Haris Aziz and Georgios Birmpas and Aris Filos-Ratsikas and Bo Li and Herv{\'e} Moulin and Alexandros A. Voudouris and Xiaowei Wu},
  title   = {Fair Division of Indivisible Goods: Recent Progress and Open Questions},
  journal = {Artificial Intelligence},
  volume  = {322},
  pages   = {103965},
  year    = {2023},
  doi     = {10.1016/j.artint.2023.103965}
}

@article{AvKa21a,
  author  = {Sergey Avvakumov and Roman Karasev},
  title   = {Envy-Free Division Using Mapping Degree},
  journal = {Mathematika},
  volume  = {67},
  number  = {1},
  pages   = {36--53},
  year    = {2021},
  doi     = {10.1112/mtk.12059},
  note    = {The statement and proof of Lemma~3.4 are corrected in the post-publication version arXiv:1907.11183v8}
}

@article{AvKa23a,
  author  = {Sergey Avvakumov and Roman Karasev},
  title   = {Equipartition of a Segment},
  journal = {Mathematics of Operations Research},
  volume  = {48},
  number  = {1},
  pages   = {194--202},
  year    = {2023},
  doi     = {10.1287/moor.2022.1260},
  note    = {arXiv:2009.09862}
}

@inproceedings{ACIW19a,
  author    = {Haris Aziz and Ioannis Caragiannis and Ayumi Igarashi and Toby Walsh},
  title     = {Fair Allocation of Indivisible Goods and Chores},
  booktitle = {Proceedings of the 28th International Joint Conference on Artificial Intelligence ({IJCAI})},
  pages     = {53--59},
  year      = {2019},
  doi       = {10.24963/ijcai.2019/8}
}

@article{ACIW22a,
  author  = {Haris Aziz and Ioannis Caragiannis and Ayumi Igarashi and Toby Walsh},
  title   = {Fair Allocation of Indivisible Goods and Chores},
  journal = {Autonomous Agents and Multi-Agent Systems},
  volume  = {36},
  number  = {1},
  pages   = {3},
  year    = {2022},
  doi     = {10.1007/s10458-021-09532-8}
}

@inproceedings{BaVe26a,
  author    = {Siddharth Barman and Paritosh Verma},
  title     = {Fair Division Beyond Monotone Valuations with Applications to Equitable Graph Partitioning},
  booktitle = {Proceedings of the 2026 Annual {ACM}-{SIAM} Symposium on Discrete Algorithms ({SODA})},
  pages     = {6613--6641},
  publisher = {SIAM},
  year      = {2026},
  doi       = {10.1137/1.9781611978971.236},
  note      = {arXiv:2501.14609}
}

@article{BBB+24a,
  author  = {Krist{\'o}f B{\'e}rczi and Erika R. B{\'e}rczi-Kov{\'a}cs and Endre Boros and Fekadu Tolessa Gedefa and Naoyuki Kamiyama and Telikepalli Kavitha and Yusuke Kobayashi and Kazuhisa Makino},
  title   = {Envy-Free Relaxations for Goods, Chores, and Mixed Items},
  journal = {Theoretical Computer Science},
  volume  = {1002},
  pages   = {114596},
  year    = {2024},
  doi     = {10.1016/j.tcs.2024.114596},
  note    = {arXiv:2006.04428}
}

@inproceedings{BSV21a,
  author    = {Umang Bhaskar and A. R. Sricharan and Rohit Vaish},
  title     = {On Approximate Envy-Freeness for Indivisible Chores and Mixed Resources},
  booktitle = {Approximation, Randomization, and Combinatorial Optimization. Algorithms and Techniques ({APPROX}/{RANDOM})},
  series    = {LIPIcs},
  volume    = {207},
  pages     = {1:1--1:23},
  year      = {2021},
  doi       = {10.4230/LIPIcs.APPROX/RANDOM.2021.1}
}

@inproceedings{BKPR24a,
  author    = {Umang Bhaskar and Gunjan Kumar and Yeshwant Pandit and Rakshitha},
  title     = {Towards Envy-Freeness Relaxations for General Nonmonotone Valuations},
  booktitle = {Proceedings of the 24th International Conference on Autonomous Agents and Multiagent Systems ({AAMAS})},
  pages     = {298--306},
  publisher = {IFAAMAS},
  year      = {2025},
  doi       = {10.65109/pvao5375},
  url       = {https://www.ifaamas.org/Proceedings/aamas2025/pdfs/p298.pdf},
  note      = {Earlier version: arXiv:2411.19881, titled ``{EF1} Allocations for Identical Trilean and Separable Single-Peaked Valuations''}
}

@article{BCF+22a,
  author  = {Vittorio Bil{\`o} and Ioannis Caragiannis and Michele Flammini and Ayumi Igarashi and Gianpiero Monaco and Dominik Peters and Cosimo Vinci and William S. Zwicker},
  title   = {Almost Envy-Free Allocations with Connected Bundles},
  journal = {Games and Economic Behavior},
  volume  = {131},
  pages   = {197--221},
  year    = {2022},
  doi     = {10.1016/j.geb.2021.11.006},
  note    = {arXiv:1808.09406}
}

@inproceedings{BLV26a,
  author    = {Vittorio Bil{\`o} and Martin Loebl and Cosimo Vinci},
  title     = {Approximately Envy-Free and Equitable Allocations of Indivisible Items for Non-Monotone Valuations},
  booktitle = {Proceedings of the 40th {AAAI} Conference on Artificial Intelligence ({AAAI})},
  pages     = {16700--16708},
  year      = {2026},
  doi       = {10.1609/aaai.v40i20.38712},
  note      = {arXiv:2503.05695}
}

@article{Budi11a,
  author  = {Eric Budish},
  title   = {The Combinatorial Assignment Problem: Approximate Competitive Equilibrium from Equal Incomes},
  journal = {Journal of Political Economy},
  volume  = {119},
  number  = {6},
  pages   = {1061--1103},
  year    = {2011},
  doi     = {10.1086/664613}
}

@inproceedings{ChSa24a,
  author    = {Vasilis Christoforidis and Christodoulos Santorinaios},
  title     = {On the Pursuit of {EFX} for Chores: Non-Existence and Approximations},
  booktitle = {Proceedings of the 33rd International Joint Conference on Artificial Intelligence ({IJCAI})},
  pages     = {2713--2721},
  year      = {2024},
  doi       = {10.24963/ijcai.2024/300}
}

@inproceedings{CVZ23a,
  author    = {Cyrus Cousins and Vignesh Viswanathan and Yair Zick},
  title     = {The Good, the Bad and the Submodular: Fairly Allocating Mixed Manna Under Order-Neutral Submodular Preferences},
  booktitle = {Web and Internet Economics ({WINE})},
  series    = {Lecture Notes in Computer Science},
  volume    = {14413},
  pages     = {207--224},
  publisher = {Springer},
  year      = {2023},
  doi       = {10.1007/978-3-031-48974-7_12},
  note      = {arXiv:2307.12516}
}

@incollection{Dold83a,
  author    = {Albrecht Dold},
  title     = {Simple Proofs of Some {Borsuk--Ulam} Results},
  booktitle = {Proceedings of the Northwestern Homotopy Theory Conference},
  series    = {Contemporary Mathematics},
  volume    = {19},
  pages     = {65--69},
  publisher = {American Mathematical Society},
  address   = {Providence, RI},
  year      = {1983},
  doi       = {10.1090/conm/019/711043}
}

@inproceedings{Igar23a,
  author    = {Ayumi Igarashi},
  title     = {How to Cut a Discrete Cake Fairly},
  booktitle = {Proceedings of the 37th {AAAI} Conference on Artificial Intelligence ({AAAI})},
  pages     = {5681--5688},
  year      = {2023},
  doi       = {10.1609/aaai.v37i5.25705},
  note      = {arXiv:2209.01348}
}

@article{Hall35a,
  author  = {P. Hall},
  title   = {On Representatives of Subsets},
  journal = {Journal of the London Mathematical Society},
  volume  = {s1-10},
  number  = {1},
  pages   = {26--30},
  year    = {1935},
  doi     = {10.1112/jlms/s1-10.37.26}
}

@article{HSSZ09a,
  author  = {Bernhard Hanke and Raman Sanyal and Carsten Schultz and G{\"u}nter M. Ziegler},
  title   = {Combinatorial {Stokes} Formulas via Minimal Resolutions},
  journal = {Journal of Combinatorial Theory, Series A},
  volume  = {116},
  number  = {2},
  pages   = {404--420},
  year    = {2009},
  doi     = {10.1016/j.jcta.2008.06.009},
  note    = {arXiv:0710.0050}
}

@inproceedings{HSVX23a,
  author    = {Hadi Hosseini and Sujoy Sikdar and Rohit Vaish and Lirong Xia},
  title     = {Fairly Dividing Mixtures of Goods and Chores under Lexicographic Preferences},
  booktitle = {Proceedings of the 22nd International Conference on Autonomous Agents and Multiagent Systems ({AAMAS})},
  pages     = {152--160},
  publisher = {IFAAMAS},
  year      = {2023},
  doi       = {10.65109/mzcw9378},
  url       = {https://www.ifaamas.org/Proceedings/aamas2023/pdfs/p152.pdf},
  note      = {arXiv:2203.07279}
}

@inproceedings{HHSY26a,
  author    = {Hadi Hosseini and {Vishwa Prakash HV} and Aditi Sethia and Jatin Yadav},
  title     = {The Landscape of Almost Equitable Allocations},
  booktitle = {Proceedings of the 25th International Conference on Autonomous Agents and Multiagent Systems ({AAMAS})},
  pages     = {2032--2040},
  publisher = {IFAAMAS},
  year      = {2026},
  doi       = {10.65109/pork6413},
  note      = {Full version: arXiv:2511.07395}
}

@misc{HeTa26a,
  author        = {Wentao He and Biaoshuai Tao},
  title         = {{EFX} for Additive Chores: Nonexistence, {Pareto} Incompatibility, and Bi-Valued Existence},
  year          = {2026},
  eprint        = {2606.08872},
  archiveprefix = {arXiv},
  primaryclass  = {cs.GT}
}

@inproceedings{HPZ26a,
  author    = {Hadi Hosseini and Shraddha Pathak and Yu Zhou},
  title     = {Non-Monotonicity in Fair Division of Graphs},
  booktitle = {Proceedings of the 40th {AAAI} Conference on Artificial Intelligence ({AAAI})},
  pages     = {17059--17066},
  year      = {2026},
  doi       = {10.1609/aaai.v40i20.38754},
  note      = {Full version: arXiv:2511.03629}
}

@article{HuHe22a,
  author  = {Halvard Hummel and Magnus Lie Hetland},
  title   = {Fair Allocation of Conflicting Items},
  journal = {Autonomous Agents and Multi-Agent Systems},
  volume  = {36},
  number  = {1},
  pages   = {8},
  year    = {2022},
  doi     = {10.1007/s10458-021-09537-3},
  note    = {arXiv:2104.06280}
}

@inproceedings{IMY25a,
  author    = {Ayumi Igarashi and Pasin Manurangsi and Hirotaka Yoneda},
  title     = {Dividing Conflicting Items Fairly},
  booktitle = {Proceedings of the 34th International Joint Conference on Artificial Intelligence ({IJCAI})},
  pages     = {3908--3915},
  year      = {2025},
  doi       = {10.24963/ijcai.2025/435}
}

@inproceedings{LMMS04a,
  author    = {Richard J. Lipton and Evangelos Markakis and Elchanan Mossel and Amin Saberi},
  title     = {On Approximately Fair Allocations of Indivisible Goods},
  booktitle = {Proceedings of the 5th {ACM} Conference on Electronic Commerce ({EC})},
  pages     = {125--131},
  publisher = {ACM},
  year      = {2004},
  doi       = {10.1145/988772.988792}
}

@article{LLSW24a,
  author  = {Shengxin Liu and Xinhang Lu and Mashbat Suzuki and Toby Walsh},
  title   = {Mixed Fair Division: A Survey},
  journal = {Journal of Artificial Intelligence Research},
  volume  = {80},
  pages   = {1373--1406},
  year    = {2024},
  doi     = {10.1613/jair.1.15800}
}

@misc{MaSu26a,
  author        = {Simon Mackenzie and Mashbat Suzuki},
  title         = {When One Good Is Not Enough: {EF1} and {Pareto} Optimality Are Not Compatible for Submodular Valuations},
  year          = {2026},
  eprint        = {2607.17811},
  archiveprefix = {arXiv},
  primaryclass  = {cs.GT}
}

@misc{ChNi26a,
  author        = {Harish Chandramouleeswaran and Prajakta Nimbhorkar},
  title         = {Approximate Envy-Freeness and {Pareto} Optimality Beyond Additivity},
  year          = {2026},
  eprint        = {2607.18220},
  archiveprefix = {arXiv},
  primaryclass  = {cs.GT},
  note          = {Version~1 (20 July 2026) titled ``Nonexistence of Simultaneously {EF1} and {Pareto} Optimal Allocations for Submodular Valuations''}
}

@article{MeZe19a,
  author  = {Fr{\'e}d{\'e}ric Meunier and Shira Zerbib},
  title   = {Envy-Free Cake Division Without Assuming the Players Prefer Nonempty Pieces},
  journal = {Israel Journal of Mathematics},
  volume  = {234},
  number  = {2},
  pages   = {907--925},
  year    = {2019},
  doi     = {10.1007/s11856-019-1939-6}
}

@inproceedings{Sega18a,
  author    = {Erel Segal-Halevi},
  title     = {Fairly Dividing a Cake after Some Parts Were Burnt in the Oven},
  booktitle = {Proceedings of the 17th International Conference on Autonomous Agents and Multiagent Systems ({AAMAS})},
  pages     = {1276--1284},
  publisher = {IFAAMAS},
  year      = {2018},
  doi       = {10.65109/mmmc8499},
  url       = {https://www.ifaamas.org/Proceedings/aamas2018/pdfs/p1276.pdf},
  note      = {Extended version: arXiv:1704.00726}
}

@inproceedings{SHS23a,
  author    = {Hila Shoshan and Noam Hazon and Erel Segal-Halevi},
  title     = {Efficient Nearly-Fair Division with Capacity Constraints},
  booktitle = {Proceedings of the 22nd International Conference on Autonomous Agents and Multiagent Systems ({AAMAS})},
  pages     = {206--214},
  publisher = {IFAAMAS},
  year      = {2023},
  doi       = {10.65109/kvxg2484},
  url       = {https://www.ifaamas.org/Proceedings/aamas2023/pdfs/p206.pdf},
  note      = {arXiv:2205.07779}
}

@misc{AMM+26a,
  author        = {Hannaneh Akrami and Simon Mackenzie and Alexander Mayorov and Kurt Mehlhorn and Shreyas Srinivas and Mashbat Suzuki and Christoph Weidenbach},
  title         = {{EFX} Need Not Exist},
  year          = {2026},
  eprint        = {2604.18216v4},
  archiveprefix = {arXiv},
  primaryclass  = {cs.GT}
}

@incollection{BCM16a,
  author    = {Sylvain Bouveret and Yann Chevaleyre and Nicolas Maudet},
  title     = {Fair Allocation of Indivisible Goods},
  booktitle = {Handbook of Computational Social Choice},
  editor    = {Felix Brandt and Vincent Conitzer and Ulle Endriss and J{\'e}r{\^o}me Lang and Ariel D. Procaccia},
  chapter   = {12},
  pages     = {284--310},
  publisher = {Cambridge University Press},
  year      = {2016},
  doi       = {10.1017/CBO9781107446984.013}
}

@inproceedings{CKM+16a,
  author    = {Ioannis Caragiannis and David Kurokawa and Herv{\'e} Moulin and Ariel D. Procaccia and Nisarg Shah and Junxing Wang},
  title     = {The Unreasonable Fairness of Maximum {Nash} Welfare},
  booktitle = {Proceedings of the 17th {ACM} Conference on Economics and Computation ({EC})},
  pages     = {305--322},
  publisher = {ACM},
  year      = {2016},
  doi       = {10.1145/2940716.2940726},
  note      = {Journal version: ACM Transactions on Economics and Computation 7(3), Article~12, 2019, doi:10.1145/3355902}
}

@misc{Dupr26a,
  author        = {Max {Dupr{\'e} la Tour}},
  title         = {Balanced Fair Division for Three Agents under General Valuations and Laminar Constraints},
  year          = {2026},
  eprint        = {2608.09437v1},
  archiveprefix = {arXiv},
  primaryclass  = {cs.GT}
}

@misc{DuIg26a,
  author        = {Max {Dupr{\'e} la Tour} and Ayumi Igarashi},
  title         = {From Cake-Cutting and Necklace-Splitting to Fair Division of Indivisible Items},
  year          = {2026},
  eprint        = {2608.04340v1},
  archiveprefix = {arXiv},
  primaryclass  = {cs.GT}
}

@book{Roth15a,
  editor    = {J{\"o}rg Rothe},
  title     = {Economics and Computation: An Introduction to Algorithmic Game Theory, Computational Social Choice, and Fair Division},
  series    = {Springer Texts in Business and Economics},
  publisher = {Springer},
  address   = {Berlin, Heidelberg},
  year      = {2016},
  doi       = {10.1007/978-3-662-47904-9}
}

@misc{ShVe26a,
  author        = {Nisarg Shah and Paritosh Verma},
  title         = {Fair Division Under {Boolean} Valuations: Beyond Normalization},
  year          = {2026},
  eprint        = {2608.29497},
  archiveprefix = {arXiv},
  primaryclass  = {cs.GT}
}

\appendix

\section{The Counting Lemma}
\label{app:count}

The key calculation counts winding on a sum of squares. We use it once
to force a nonzero winding and a second time, with weights supplied by
the first count, to force two successive nonzero windings.

\paragraph{A count modulo three}
A $d$-cube specifies $d$ insertions of distinct items, with all other
items fixed. Each moving item is either unassigned (initial) or in its
specified slot (final). The initial corner must leave at most four items
unassigned. Thus vertices, edges and squares are cubes of
dimensions $0,1,2$. Order the moving items from right to left in the given
item order. The boundary $\partial$ of a cube is the alternating sum
over its moving items of the final face minus the initial face, with
sign $(-1)^{k-1}$ for the $k$th moving item. In particular the boundary
of an edge is its endpoint minus its start. Around a square we follow
the boundary by inserting the rightmost moving item first on the forward
route.

Work with formal sums of cubes with integer coefficients, extending
all operations by linearity. Write $\Sigma=1+\rho+\rho^2$. Suppose a
vertex sum $V$, an edge sum $E$ and a square sum $F$ satisfy
\[
            \partial E=(\rho-1)V,\qquad \partial F=\Sigma E .
\]
Let $|V|$ denote the sum of the coefficients of $V$, with signs.
Write $s(E)$ for the sum of the edge steps and $w(F)$ for the sum of
the square windings. Since the steps are invariant under $\rho$,
\[
 6w(F)=s(\partial F)=3s(E),\qquad
 s(E)\equiv\theta(\partial E)=\theta((\rho-1)V)\equiv2|V|\pmod6 .
\]
Consequently,
\begin{equation}
\label{eq:twice}
                         w(F)\equiv |V|\pmod3 .
\end{equation}

\paragraph{Sums with the required boundaries}
We construct five cube sums $C_0,\ldots,C_4$. A word $[s_0,\ldots,s_d]$
of slot labels denotes the following sum of $d$-cubes. Choose $d$ marked
positions in all possible ways. Reading from right to left, fill the
$d+1$ unmarked intervals with $s_0,\ldots,s_d$. At the $k$th mark use
the difference of the two insertion edges
\[
                         e_{s_k}-e_{s_{k-1}},
\]
where $e_s$ inserts that item into $s$. Expand the differences by
linearity. For example, $[0,1]$ moves the items one at a time from
slot $0$ to slot $1$, going through the unassigned state for each item.
Here $[s]$ alone puts every item in $s$.

For $d\ge1$ we have the boundary formula
\begin{equation}
\label{eq:word}
 \partial[s_0,\ldots,s_d]
   =\sum_{k=0}^d(-1)^k[s_0,\ldots,\widehat{s_k},\ldots,s_d],
\end{equation}
where a hat means omission. Indeed, fix all marks but one. The boundary
of its edge difference is $s_k-s_{k-1}$, as the unassigned terms cancel.
Summing over its possible positions telescopes from the entire gap filled
with $s_{k-1}$ to the entire gap filled with $s_k$. For an internal
omission of $s_k$ the two contributions have the same sign and combine
by
\[
 (e_{s_k}-e_{s_{k-1}})+(e_{s_{k+1}}-e_{s_k})
       =e_{s_{k+1}}-e_{s_{k-1}} .
\]
The two end omissions each occur just once. For instance,
$\partial[0,1,2]=[1,2]-[0,2]+[0,1]$.

On formal words let $\pi$ prefix the symbol $0$ and let $\rho$ add one
to each symbol modulo three. Use the alternating omission rule for
word boundaries before expanding into cubes. Separating the term that
omits the initial $0$ gives
$\partial \pi A=A-\pi\partial A$ for any sum $A$ of positive-dimensional
words. Set
\[
\begin{aligned}
 C_0&=[0], & C_1&=[0,1], & C_2&=\pi\Sigma C_1,\\
 && C_3&=\pi(\rho-1)C_2, & C_4&=\pi\Sigma C_3 .
\end{aligned}
\]
Since $\Sigma(\rho-1)=(\rho-1)\Sigma=0$, each sum to which we apply $\pi$
has zero boundary. By~\eqref{eq:word}, after expansion we have
\[
 \partial C_1=(\rho-1)C_0,\quad \partial C_2=\Sigma C_1,\quad
 \partial C_3=(\rho-1)C_2,\quad \partial C_4=\Sigma C_3 .
\]
These are the boundary relations of the minimal free resolution of $\Z$ over
the group ring of the cyclic group of order three, whose boundary maps
alternate between multiplication by $\rho-1$ and by $\Sigma$
\citep[Definition~3.3]{HSSZ09a}. \citet{HSSZ09a} use chain maps to this
resolution to obtain $\Z_k$-combinatorial Stokes formulas, from which they
derive Dold's theorem \citep[Theorems~4.2 and~5.14]{HSSZ09a}.
Equation~\eqref{eq:twice} is a count of this type.
A word with adjacent equal labels contributes zero. Thus only the
nonzero shifts $a$ in $\Sigma C_1$ contribute to $C_2$, giving words
$[0,a,1+a]$. Only the shifted term contributes to $C_3$, giving
$[0,1,1+a,2+a]$. Applying the same reasoning with a shift $b$ gives
\[
           C_4=\sum_{a,b\in\{1,2\}}[0,b,b+1,b+1+a,b+2+a].
\]
Read from left to right along the items, these are exactly the intervals
in~\eqref{eq:family}. The first application of~\eqref{eq:twice}, to
$C_0,C_1,C_2$, gives $w(C_2)\equiv1\pmod3$.

\paragraph{Using a final square as a weight}
For a cube $C$ of dimension $d=2,3,4$, choose two moving items to insert
last. Call this pair $J$ and the other $d-2$ moving items $U$.
Let $I_U$ be the initial face on which only $U$ moves, and $F_J$ the
final square on which $J$ moves after all of $U$ has been inserted. Put
\[
                   W(C)=\sum_{U,J}\varepsilon(U,J)\,w(F_J)\, I_U .
\]
Here $\varepsilon(U,J)$ is the sign of the permutation listing $U$ first
and $J$ second, preserving the order inside each block. On a square,
$W$ gives its initial vertex weighted by its winding. On a four-dimensional
cube it gives six initial squares, each weighted up to sign by the winding
of the square immediately following it.

The operation $W$ commutes with $\rho$ because windings are invariant.
The crucial point is that weighting also commutes with taking boundaries, so
\[
                \partial W(C)=W(\partial C)\qquad(d=3,4).
\]
To check this, fix the $d-3$ items $K$ left free in an output face.
There are three remaining moving items. Pick one of them, $k$, and
call the other two $J$. On the left we first weight the face on
$K\cup\{k\}$ by the winding on $J$, then take its boundary in $k$.
On the right we fix $k$ first and then weight the face on $K$.
Both orders give the sign of the list $(k,K,J)$ for a final face
and its negative for an initial face.

When $k$ is fixed at its final endpoint, the weights agree. When $k$
is fixed at its initial endpoint, the left weight still uses the winding
with $k$ final, whereas the right weight uses the winding with $k$
initial. All three choices of $k$ now give the same output face.
Their signs alternate, so the difference is, up to an overall sign,
the sum of windings on the oriented boundary of the three-dimensional
cube with $K$ final. It vanishes because each edge occurs twice in
opposite directions.

\begin{proof}[Proof of Lemma~\ref{lem:count}]
By these two identities, $W(C_2),W(C_3),W(C_4)$ satisfy the same boundary
relations as $C_0,C_1,C_2$. Applying~\eqref{eq:twice} again gives
\[
     w(W(C_4))\equiv |W(C_2)|=w(C_2)\equiv 1\pmod3 .
\]
The left side is a signed sum of products of the windings of two
successive squares. At least one product is nonzero, and its four
insertions belong to a pattern in~\eqref{eq:family}.
\end{proof}

\clearpage
\section{Rankings on the First Square}
\label{app:local}

We prove Lemma~\ref{lem:stable}. Recall that two agents, called the chain
agents, each rank
\[
                  y+h < x < z < y < x+g .
\]
Write $j$ for the third agent. The bundles $\bar x,\bar z,\bar y$ are
obtained from $x,z,y$ by removing at most one mark of the first square
per slot. We write inequalities in the strict order of the agent under
discussion. For that agent put
\[
             \hat x=\max\{x,\bar x\},\qquad \check y=\min\{y,\bar y\}.
\]
Thus $\hat x$ is her preferred version of $x$ and $\check y$ her less
preferred version of $y$. We will prove $\hat x<\check y$ for at least two agents. The quantities
$\hat x,\check y$ describe rankings. Each pass below still uses at most one deletion.

\subsection{Two pairs of completions}

Write $[ST]$ for the completion of $Q$ that adds $g$ to $S$ and $h$
to $T$. We always list bundles in the order $X,Z,Y$. Recall the
matching rule. When both chain agents accept a slot, the two remaining
slots cannot be accepted by distinct agents.

At $[XY]$ both chain agents accept $X$ and $Z$, since $x+g$ is
highest and $z$ passes against it by dropping $g$. At $[XZ]$ both
accept $X$ and $Y$. Here $x+g$ passes against $z+h$ by dropping $h$,
and $y$ passes against each target by dropping its added item. Thus nobody
accepts $Y$ at $[XY]$ or $Z$ at $[XZ]$. For every agent this gives
\begin{equation}
\label{eq:bounds}
\begin{aligned}
 y+h>x &\quad\Longrightarrow\quad y+h<\bar z,\quad y+h<z,\quad y<z,\\
 z+h>x &\quad\Longrightarrow\quad z+h<\check y,\quad z<y .
\end{aligned}
\end{equation}
Indeed, in either line the held bundle passes against $x+g$ by dropping
$g$, so it must fail against the untouched slot. In particular $z+h<y$
for both chain agents.

The next table groups four completions into two pairs. In each row the
bold slot is accepted by both chain agents. The last column gives a
sufficient condition for a chain agent to accept the other slot among
$Y,Z$.
\begin{center}
\begin{tabular}{@{}ccccccl@{}}
\toprule
Pair & Completion & $X$ & $Z$ & $Y$ & Both accept & Additional choice\\
\midrule
1 & $[YY]$ & $x$ & $z$ & $y+g+h$ & $\mathbf Z$ & $Y$ if $y+g>z$\\
  & $[YZ]$ & $x$ & $z+h$ & $y+g$ & $\mathbf Y$ & $Z$ if $y+g<z$\\
\addlinespace
2 & $[ZX]$ & $x+h$ & $z+g$ & $y$ & $\mathbf Y$ & $Z$ if $z+g>y$\\
  & $[ZY]$ & $x$ & $z+g$ & $y+h$ & $\mathbf Z$ & $Y$ if $z+g<y$\\
\bottomrule
\end{tabular}
\end{center}
For the bold choices in the first pair, drop $g$ from $y+g+h$ at $[YY]$
and from $y+g$ at $[YZ]$, using $y+h<x<z$ and $z+h<y$. In the second pair,
$y$ passes against each target by dropping its added item, and $z+g$
passes by dropping $g$. For the last column, drop $h$ if needed.

\begin{lemma}
\label{lem:pair}
Within each pair, if anyone accepts $X$ in one row, nobody accepts $X$ in
the other.
\end{lemma}

\begin{proof}
Suppose $r$ accepts $X$ in the first row of a pair and $s$ accepts $X$
in the second. By the matching rule, only $r$ can accept the additional
choice in the first row and only $s$ in the second. Yet each chain agent
has an additional choice in at least one row, by the opposite inequalities
in the last column. Hence $r,s$ are the two distinct chain agents, each
accepting all three slots in her row. This locks $j$ to the bold slot in both rows.
In the first pair this forces both $z>y+g$ and $y+g>z$ for $j$, by
testing deletion of $h$ from the rejected slot. In the second pair it
forces both $y>z+g$ and $z+g>y$, using the intact bundles in $[ZX]$
and deleting $h$ in $[ZY]$.
\end{proof}

\subsection{Two consequences of the table}

\begin{lemma}
\label{lem:first-test}
If a chain agent $i$ has $\hat x>z$ or $x>\bar z$, then one of the following
holds.
\begin{enumerate}
\item Every agent has $x<z$ and $y+g<z$. Every agent with $\hat x>z$ also
has $\hat x<\check y$.
\item Both agents other than $i$ have $\hat x<z$, $x<\bar z$ and $x+h<z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Agent $i$ accepts $X$ at $[YY]$. The hypothesis gives a pass against $z$,
and dropping $g$ leaves $y+h<x$ in the other slot. Hence nobody accepts
$X$ at $[YZ]$ by Lemma~\ref{lem:pair}. At $[YY]$ the matching rule excludes
$Y$ for both other agents.

For each of those other agents the highest of $x,z,y+g$ must be $z$.
If $x$ were highest she would accept $X$ at $[YZ]$ by dropping $h$ from
$z+h$. If $y+g$ were highest she would accept $Y$ at $[YY]$ by dropping
$h$ from her own bundle.

If $y+g<z$ also for $i$, consider any agent with $\hat x>z$. At $[YZ]$
she passes from $x$ against $y+g$ using $\hat x$, so she must fail against
$z+h$. Hence $x\le \hat x<z+h<\check y$ by~\eqref{eq:bounds}, giving the first
conclusion.

Otherwise $y+g>z$ for $i$. She accepts all three slots at $[YY]$, locking
both other agents to $Z$. In particular $\hat x<z$ and $x<\bar z$ for both.
Now consider $[YX]=(x+h,z,y+g)$.
Agent $i$ accepts $Y$, since $y+g>z>x$ and she can drop $h$ from the
target. Both others accept $Z$ by the same deletion. Neither can
therefore accept $X$, which gives $x+h<z$ for both, since $y+g<z$.
\end{proof}

\begin{lemma}
\label{lem:second-test}
Suppose an agent $r$ has $\hat x>\check y$ and $\hat x>y+h$. Then
\begin{enumerate}
\item every chain agent other than $r$ has $x+h<y$, and nobody accepts
$Z$ at $[XX]$,
\item if also $\check y<z$ for $r$, then $x+h>z$ for $r$ and $\hat x<\check y$ for both
other agents.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose first that someone accepts $X$ at $[ZX]$. By Lemma~\ref{lem:pair},
nobody accepts $X$ at $[ZY]$. Thus $z+g>\hat x$ for $r$, since otherwise she
could use $\hat x$ against each target there. Now $r$ can accept $Z$ at $[ZX]$,
dropping $h$ from $x+h$ and comparing with the version $\check y$ of $y$.
Since both chain agents accept $Y$, only $r$ can accept $X$ and the others
are locked to $Y$. For both others $x+h<y$ and $z<y$, so $y+h<x$ by
\eqref{eq:bounds}. Neither can have $\hat x>\check y$, since the same argument
would let her accept $Z$ at $[ZX]$ too.

If nobody accepts $X$ at $[ZX]$, both chain agents have $x+h<y$.
Indeed, $x+h>y>z$ would suffice to accept $X$ by dropping $g$ from $z+g$.

In either case two agents have $x+h<y$ and $z<y$. Both accept $Y$ at
$[XX]=(x+g+h,z,y)$ by dropping $g$, and both chain agents accept $X$
there by dropping $h$. Hence nobody accepts $Z$. If $\check y<z$ for $r$, she
passes from $z$ against $y$, so she must fail against $x+g+h$. Dropping
$g$ gives $x+h>z$. She can now accept $X$ at $[ZX]$ using $z$ and $\check y$
as targets in the two separate comparisons. The first paragraph applies.
\end{proof}

\subsection{Keeping the lowest slot below the highest}

If neither chain agent has $\hat x>\check y$, the two themselves have $\hat x<\check y$.
Otherwise let $i$ be a chain agent with $\hat x>\check y$. Since $\hat x\ge x>y+h$,
Lemma~\ref{lem:second-test} gives $\hat x<\check y$ for both others whenever $\check y<z$ for $i$.

It remains to consider $\hat x>\check y>z$ for $i$. In this case
only the second conclusion of Lemma~\ref{lem:first-test} is possible.
Both others have $\hat x<z$ and $x+h<z$. They pass from $z$ against $x+g+h$ by dropping $g$. Since nobody
accepts $Z$ at $[XX]$ by Lemma~\ref{lem:second-test}, both must fail
from $z$ against $y$.
Consequently both have
\begin{equation}
\label{eq:high}
                   \hat x<z<\check y \qquad\text{and}\qquad \bar z<y .
\end{equation}
This proves the stronger comparison in Lemma~\ref{lem:stable}.

\subsection{Ruling out a majority cycle}

If $\bar z=z$ and $z\majlt\bar x$, apply Lemma~\ref{lem:first-test} to a
supporting chain agent. Its second conclusion is impossible because
another agent also has $\hat x>z$. Thus both supporters have $z<\hat x<\check y$, so
$z\majlt\bar y$. If instead $\bar x\majlt z$, then $\bar x$ is lowest
since $\bar x\majlt\bar y$. Either way the majority is transitive.

It remains to consider a removal from $Z$. A cycle could only be
\[
                 \bar x\majlt\bar y\majlt\bar z\majlt\bar x .
\]
One agent $r$ would have $\bar y<\bar z<\bar x$. Hence $\hat x>\check y$ and
$\hat x>y+h$ for $r$, the latter by~\eqref{eq:bounds} if $y+h>x$.
Lemma~\ref{lem:second-test} applies. At most one of $X,Y$ has also lost
an item.

\paragraph{If $X$ is unchanged}
Two agents have $\bar z<x$. Applying Lemma~\ref{lem:first-test} to a
supporting chain agent gives its first conclusion, since the second
excludes the other supporter. Thus $x<z$ and $y+g<z$ for everyone.
Agent $r$ has $\check y\le\bar y<\bar z<x<z$, so $x+h>z$ for $r$ by
Lemma~\ref{lem:second-test}. At $[YX]=(x+h,z,y+g)$ give $X$ to $r$,
$Y$ to a chain agent different from $r$ (who has $x+h<y$ and can
drop $g$), and
$Z$ to the remaining agent (who can drop $h$). This is an \EFone{} assignment.

\paragraph{If $Y$ is unchanged}
Now $y<\bar z<\bar x$ for $r$. If $r$ were a chain agent, she would have
$\hat x>\check y=y>z$ and~\eqref{eq:high} would give $\bar z<y$ for both others,
contrary to $y\majlt\bar z$. Thus $r=j$. Name the chain agents $i,\ell$
so that $\bar z<y$ for $i$ and $y<\bar z$ for $\ell$, as required by the
cycle.

Both chain agents have $x+h<y$ by Lemma~\ref{lem:second-test}, so they
accept $Y$ at $[YX]$ by dropping $g$. At $[XX]$ nobody accepts $Z$.
Agents $\ell,j$ pass from $z$ against $y$ using $\bar z$, so they fail
against $x+g+h$. In particular, for both of them,
\begin{equation}
\label{eq:transfer}
                   x+h>z,\qquad x+g+h>\bar z>y .
\end{equation}

Some chain agent has $y+g>z$. Otherwise both accept $Z$ at $[YX]$ and
$\ell$ accepts $X$ there too, contradicting the matching rule. Thus some
chain agent accepts $Y$ at $[YY]$, so $j$ cannot accept $X$ there.
It follows that $z$ is above both $x$ and $y$ for $j$. Indeed, if $x$
or $y$ were highest among $x,y,z$, then $\hat x\ge\bar x>y$ and $\hat x\ge x$
would give a pass against $z$, and~\eqref{eq:bounds} would give $y+h<x$,
a pass against $y+g+h$.

Now $j$ accepts both $Z$ and $X$ at $[YX]$, since $x+h>z>\max\{x,y\}$
and she can drop the added item from either target. This locks both chain
agents to $Y$. Their failures toward $Y$ give
\[
        y+g>x+h \quad\text{and}\quad y+g>\bar z
        \qquad\text{for both chain agents.}
\]

\paragraph{One final move}
Let $u$ be the mark with $\bar z=z-u$. Move it from $Z$ to $X$ in
$[YX]$ and $[XX]$, and put $\tilde x=x+h+u$. The resulting completions of
the same pattern are
\[
                   (\tilde x,\bar z,y+g) \qquad\text{and}\qquad
                   (\tilde x+g,\bar z,y).
\]
In the first, both chain agents accept $Y$ by dropping $u$ from $\tilde x$.
Agent $\ell$ also accepts $Z$, since $\bar z>y>x+h$ for her. She drops
$g$ against $y+g$ and $u$ against $\tilde x$.
If $\tilde x>\bar z$ for $j$, she accepts $X$ by dropping $g$ from $y+g$.
Then $j$ can receive $X$, $i$ can receive $Y$ and $\ell$ can receive $Z$. Hence $\tilde x<\bar z$
for $j$, who accepts $Z$ instead.
If $\tilde x>y$ for $i$, she accepts $X$ by dropping $g$ against $y+g$ and
using $\tilde x>y>\bar z$. Then $i$ can receive $X$, $\ell$ can receive $Y$ and $j$ can receive $Z$.
Thus $\tilde x<y$ for $i$.

In the second completion give $Y$ to $i$ and $Z$ to $j$. Each drops
$g$ from $\tilde x+g$ when comparing with $X$. Give $X$ to $\ell$, who drops
$u$ and uses~\eqref{eq:transfer}. This last matching is the required
contradiction and proves Lemma~\ref{lem:stable}.

\end{document}